\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbf F}

\newcommand{\E}{\mathbb E}

\title{Second Moments of Hecke Traces and Vertical Sato--Tate}
\author{Zhongpai Gao\thanks{United Imaging Intelligence, Boston, MA, USA. E-mail: gaozhongpai@gmail.com. ORCID: \href{https://orcid.org/0000-0003-4344-4501}{0000-0003-4344-4501}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a prime $p$, add the squared normalized Hecke traces over
the even weights up to $K=p^a$ at level one. For every fixed
$0<a<1/2$ the result is $K^2/48$ with a power saving in both the
relative error and the proportion of exceptional primes.
Without a zero hypothesis we obtain a mean-square saving
for $0<a<3/20$. At $a=1/8$ the mean square of the relative error
over $X<p\le 2X$ is $O_\varepsilon(X^{-1/8+\varepsilon})$.
A separate argument using OpenAI's theorem on poles and Tate
multiplicities gives a mean-square saving for $0<a<1/4$.
For $0<a<1/6$ it also gives the leading term. After dividing the
sum by $K^2$ and centering at $1/48$, the mean square is asymptotic
to the prime average of $p^{-a}/432$. Both upper bounds allow
disjoint weight intervals chosen after seeing the prime.
\end{abstract}

\section{Introduction}

For a prime $p$, let $\tau_k(p)$ be the trace of the Hecke operator
$T_p$ on $S_k(\mathrm{SL}_2(\mathbf Z))$, divided by $p^{(k-1)/2}$.
In an eigenbasis this is a sum of real numbers in $[-2,2]$.
Squaring the sum introduces products from different eigenforms.
How much do those products affect the answer when we add the
squares over a short range of weights?

The natural benchmark is the number of eigenforms counted with
multiplicity. At even weights the dimension is $k/12+O(1)$, so
the total up to $K$ is $K^2/48+O(K)$. We estimate the error
relative to this scale, keeping the prime fixed inside each sum.

\begin{theorem}[Sharp cutoff at level one]\label{thm:power}
Fix $0<a<1/2$. Put $K=p^a$ and
\[
 S_p=K^{-2}\sum_{\substack{4\le k\le K\\ k\ {\rm even}}}|\tau_k(p)|^2 .
\]
There exists $\epsilon_a>0$ such that
\[
 \frac1{\pi(2X)-\pi(X)}\sum_{X<p\le2X}
       \left|S_p-\frac1{48}\right|\ll_a X^{-2\epsilon_a}.
\]
In particular $|S_p-1/48|\le X^{-\epsilon_a}$ except for
$O_a(\pi(X)X^{-\epsilon_a})$ primes in this interval.
For $0<a<3/20$ we also have
\[
 \frac{\sum_{X<p\le2X}|S_p-1/48|^2}{\pi(2X)-\pi(X)}
 \ll_{a,\varepsilon} X^\varepsilon\max(X^{-a},X^{5a-3/4}).
\]
\end{theorem}

The absolute value is inside the prime average. Large positive
and negative errors cannot cancel. For $0<a<3/20$ the mean square saves any exponent below
$\min(a,3/4-5a)$. The two terms balance at $a=1/8$.
By Cauchy--Schwarz one may take any
$\epsilon_a<\min(a,3/4-5a)/4$ in the first bound.
The estimate allows exceptional primes. In Theorem~\ref{thm:power} for $a\ge3/20$ we
do not specify $\epsilon_a$ or claim the interval bound below.

\paragraph{Choosing intervals after seeing the prime.}
For $0<a<3/20$ write $H=X^a$, $\sigma=\min(a,3/4-5a)$
and $d_k=\dim S_k(\mathrm{SL}_2(\mathbf Z))$. In fact
\[
 \frac{1}{\pi(2X)-\pi(X)}
 \sum_{X<p\le2X}\max_{\mathcal I}
 \sum_{I\in\mathcal I}\left|\sum_{\substack{k\in I\\2\mid k}}
              (\tau_k(p)^2-d_k)\right|^2
 \ll_{a,\varepsilon}H^4 X^{-\sigma+\varepsilon}.
\]
Here $\mathcal I$ runs over disjoint intervals in $[4,(2X)^a]$.
In particular, take $0<\eta<\sigma/2$. Outside a proportion
$O_{a,\eta}(X^{-\eta/2})$ of the primes, every interval in $[H/2,H]$
of length at least $HX^{-\sigma/2+\eta}$ has relative error
$O_{a,\eta}(X^{-\eta/2})$ against its own total dimension.
Indeed that dimension is $\gg H^2 X^{-\sigma/2+\eta}$, so
Markov's inequality with $\varepsilon=\eta/2$ suffices.

\paragraph{What a zero theorem adds.}
In the square of the error each pair of distinct forms can recur
in either order. These repetitions predict the constant $1/432$
below. Testing this prediction requires controlling products
involving up to four different forms.

\begin{theorem}[With the Galois input of OpenAI]\label{thm:four}
Use the pole and Tate multiplicity theorem of \cite[Section~9]{BSD}
for the tensor constructions specified in Section~\ref{sec:new}.
For $0<a<1/4$, the estimate above for the maximum over disjoint
intervals holds with $\sigma=\min(a,1/2-2a)$. In particular, for
the average $\E_X$ over $X<p\le2X$,
\[
 \E_X |S_p-1/48|^2
 \ll_{a,\varepsilon} X^\varepsilon(X^{-a}+X^{2a-1/2}).
\]
For $0<a<1/6$ we have
\[
 \lim_{X\to\infty} X^a\E_X |S_p-1/48|^2
       =\frac{2^{1-a}-1}{432(1-a)} .
\]
\end{theorem}

At $a=1/6$ the upper bound is $O_\varepsilon(X^{-1/6+\varepsilon})$.
The two scales meet there, so the limit formula stops short of
this endpoint. Theorem~\ref{thm:power} and its interval estimate in
the original range are independent of \cite{BSD}.

\paragraph{Where the proofs meet.}
Our earlier versions~\cite{EarlierVersion,SecondVersion} reached
$a=1/6$ and $a=33/200$, respectively. We use two independent
arguments that overlap. For $a=1/8$ one can go straight to
Section~\ref{sec:short}.
\begin{itemize}
\item For $0<a<3/20$, pairing two distinct eigenforms gives a
four-dimensional representation with determinant one. This lets
us count the same square at $p$, $16p$, $81p$ and more generally
$pr^4$. After the functional equation we recover a second average
by splitting the coefficients back into the original eigenforms.
\item For $149/1000\le a<1/2$, Sections~2--6 compare the trace
sum with a sum over rational frequencies. When two frequencies
are close we must estimate a square involving four denominators.
Using their full product forces every shared prime to divide the
new frequency numerator. Section~\ref{sec:four} counts the cost
of these primes, including their higher powers.
\end{itemize}
For example, at $a=0.149$ the short-sum bound gives
$O_\varepsilon(X^{-1/200+\varepsilon})$ in mean square.
At $a=0.150$ the longer-sum proof already applies.

\paragraph{Comparison with earlier work.}
Jung and Sardari~\cite[Theorem~1.3]{JungSardari} bound a sum of
trace squares on newspaces of fixed squarefree level $N>1$ at
weights comparable to $\sqrt p$. Petrow~\cite[Theorem~1.1]{Petrow}
bounds individual traces for $k\ge p^{3/10+\eta}$ at fixed level.
Bober et al.~\cite[Theorem~1.1]{BoberEtAl} and Kuan and
Lesesvre~\cite[Theorem~1]{KuanLesesvre} study signed first moments
near the square-root scale under GRH, the latter with Petersson
weights. At fixed weight the prime average recovers the dimension
by Rankin--Selberg orthogonality~\cite[Theorems~2.5--2.6]{KanekoThorner}.
Here the weight range grows with the prime. The positive
Rankin--Selberg coefficients used in Section~\ref{sec:short}
also occur in the large sieve of Pascadi and Thorner~\cite{PT}.
We use a particular determinant term and the archimedean factors
specific to pairs of equal weights. The idea of isolating an
invariant term inside a positive expression was also motivated
by the discussion of traces in~\cite[Section~1.2]{OAI}. Theorem~\ref{thm:power} uses no result on zeros of elliptic curve $L$-functions.

\paragraph{The proof for longer sums.}
The trace formula converts a sum over modular forms into a sum
over elliptic curves. The first nonzero level-one space occurs at
weight 12. It has just one normalized eigenform, the discriminant
form $\Delta$. Its $p$th Fourier coefficient divided by $p^{11/2}$
gives $\tau_{12}(p)$. We can also compute this trace by counting
points on curves over $\F_p$ and averaging a polynomial of degree
ten in the point count.
Using the latter description at all weights produces a Fourier
series with rational frequencies.

When we take its absolute square, a frequency paired with itself
contributes to the expected answer. Two different frequencies
usually oscillate fast enough to cancel. Section~\ref{sec:four}
handles the difficult pairs, those so close that the oscillation
alone is too slow. Section~\ref{sec:heat} uses that estimate
for a smooth weight. Section~\ref{sec:diag} evaluates the equal
frequencies, and Section~\ref{sec:close} restores the last weight
without rounding away the error.

The accompanying \emph{Fixed Levels, Variances and Vertical
Sato--Tate} (included in the source archive) treats other levels, variances and the sampling model
of~\cite{EarlierVersion}. The proof here is independent of those
extensions. The full exponent range concerns only level one.

\section{From point counts to rational frequencies}\label{sec:power}

In Sections~2--6 take $149/1000\le a<1/2$. Write
\[
 b=1/2-a,\quad 0<b\le.351,\qquad
 T=p^{2a},\quad x=p^{-b},\quad c=x^2,\qquad X<p\le2X.
\]
We smooth the sum by giving weight $k$ the factor
$\exp(-(k-1)^2/T)$. The scale $T=K^2$ makes this factor about
$e^{-1}$ near the last weight of interest. We use $\E_X$ for the average
over these primes. All power savings may depend on the fixed $a$.

Write $e(v)=\exp(2\pi i v)$, $e_d(v)=e(v/d)$, and let $\tau(d)$
denote the number of divisors. A bar on a unit in a congruence
denotes inversion. Integrals over real angles use radians.

\subsection{The trace formula}
Choose a nonsingular equation $y^2=x^3+Ax+B$ uniformly over
$\F_p$, $p\ge5$. Put $t=p+1-\#E(\F_p)$,
$\theta_t=\arccos(t/(2\sqrt p))$, $f_t=(1+\cos\theta_t)/2$.
Let $D_t=4p-t^2>0$ and $\Delta_p=(4\sqrt p)^{-1}$. We use the Hurwitz
class number $H(D)$ with the normalization $H(3)=1/3$, $H(4)=1/2$.
By Deuring's theorem, the $\F_p$-isomorphism classes with trace $t$,
each weighted by $2/\#\operatorname{Aut}_{\F_p}(E)$, have total weight
$H(D_t)$~\cite[Theorem~14.18]{Cox}\cite[(1.5)--(1.6)]{Lenstra}. A class
contains $(p-1)/\#\operatorname{Aut}_{\F_p}(E)$ equations, so
$(p-1)H(D_t)/2$ equations have trace $t$. Dividing by $p(p-1)$
gives the probability of trace $t$ $\Delta_p\sigma(f_t)F(t)$, where
$\sigma(f)=(8/\pi)\sqrt{f(1-f)}$ and $F(t)=\pi H(D_t)/\sqrt{D_t}$
is the correction to the sampled Sato--Tate mass.

Write $-D_t=d_0l^2$ with $d_0$ fundamental and $\chi=\chi_{d_0}$.
Let $\rho_t(n)$ count roots of $x^2-tx+p$ modulo $n$ and set
$b_t=\lambda_{\rm L}*\rho_t$, with $\lambda_{\rm L}$ the Liouville function.
The change $x\mapsto t-2x$ identifies the roots modulo $n$ with the
classes $b\bmod 2n$ satisfying $b^2\equiv-D_t\pmod{4n}$, including at
$2$. Zagier's formula~\cite[Proposition~3]{Zagier} gives
\[
 b_t=c_t*\chi,\qquad
 c_t(n)=\sum_{\substack{ge^2=n\\ge\mid l}}\mu(g)\chi(g)e,\qquad
 F(t)=\sum_{n\ge1} b_t(n)/n .
\]
The last series converges in ordinary order because $c_t$ has
finite support and $\chi$ is nonprincipal. Its value at $s=1$ is
the class-number formula for the orders of discriminant dividing
$-D_t$ by a square~\cite[Theorem~7.24]{Cox}.
The Birch--Ihara formula~\cite[Theorems~2--3]{KaplanPetrow} gives
\[
 \E\frac{\sin((k-1)\theta_t)}{\sin\theta_t}
 =-p^{-1/2}(\tau_k(p)+p^{-(k-1)/2})\qquad(k\ge4,\ k\text{ even}).
\]
Twisting by a nonsquare pairs traces $t$ and $-t$,
so the odd polynomial moments vanish. For $\Re h>0$ put
$G_h(v)=\sum_{j\in\mathbf Z}e^{-hj^2/2}e^{ijv}$,
$s=2\sqrt p\cos\phi$ and $w=2\sqrt p\sin\phi$. Define
\[
 \mathcal D_h(U)=\sum_t U(t)(G_h(\phi-\theta_t)-G_h(\phi+\theta_t)),
 \quad \|V\|_{\rm ang}^2=\frac1{8\pi^3p}\int_0^\pi |V|^2\,d\phi .
\]
Let $\Pi$ delete the $\sin\phi$ term. The coefficient of
$\sin(j\phi)$ for $U=F$ is $4\pi\sqrt p\,e^{-hj^2/2}$
times the expected value of $\sin(j\theta_t)/\sin\theta_t$.
With $h=z/T$, $\Re z=1$, sine orthogonality gives
\begin{equation}\label{eq:odd-heat}
 M_p(z):=\frac1T\sum_{\substack{k\ge4\\ k\ {\rm even}}}
 |\tau_k(p)|^2 e^{-z(k-1)^2/T}
 =\frac1{8\pi^3pc}\int_0^\pi(\Pi\mathcal D_{z/T}(F))^2\,d\phi
 +O(p^{-1}).
\end{equation}
Here $|\tau_k(p)|\ll k$ by the Ramanujan bound, so the terms
involving $p^{-(k-1)/2}$ fit in the error. The square under
the integral has no conjugation.

\subsection{Fourier coefficients}
Use a smooth function $\psi$ equal to one up to $1$ and zero
from $2$ on. Add a bump inside $(1,2)$ to make its continued
Mellin transform vanish at $-1/2$. Put
$F_B(t)=\sum_n b_t(n)\psi(n/B)/n$ for $2B<p$.
On the trace grid $F_B(t)\ll_\varepsilon X^\varepsilon$ by
the finite convolution above.
To compute its coefficients, first expand for $0\le A<B<p$ $\sum_{A<n\le B}b_t(n)/n$ into
$e(at/d)=\exp(2\pi i at/d)$ at reduced fractions $a/d$ with $d\le B$.
Every root modulo $n<p$ is a unit. Fourier inversion of
$t=x+p/x\bmod n$ gives the Kloosterman sum $S(a,ap;n)$, where
$S(m,n;d)=\sum_{x\bmod d}^{*}e((mx+nx^{-1})/d)$ and the star
restricts the sum to units. Reducing
the frequency to denominator $d$ contributes a factor
$\varphi(n)/\varphi(d)$, by the surjection of unit groups.
After convolution the coefficient is
\[
 \frac{S(a,ap;d)}{\varphi(d)}\sum_{A<n\le B}\frac{h_d(n)}n,
 \qquad
 h_d(n)=\sum_{\substack{m\mid n\\d\mid m}}\lambda_{\rm L}(n/m)\frac{\varphi(m)}m .
\]
The sign of the Fourier phase is immaterial since
$S(-a,-ap;n)=S(a,ap;n)$. The coefficient at $d=1$ uses the zero frequency modulo one.

Multiplying the local factors gives the Dirichlet series
$\varphi(d)d^{-1-s}\zeta(2s)\zeta(s+1)^{-1}
 \prod_{\ell\mid d}(1-\ell^{-1-s})^{-1}$ for $h_d$.
Expanding the three factors after $d^{-1-s}$ into a square,
a divisor $m$ with weight $\mu(m)/m$, and an integer $j$ supported
on primes dividing $d$ with weight $1/j$ gives
\[
 \sum_{n>A}\frac{|h_d(n)|}n
 \ll\frac{\varphi(d)}{d^2}\min(1,\sqrt{d/A}),
\]
with the minimum interpreted as $1$ at $A=0$. For the tail, sum
$s^{-2}m^{-2}j^{-2}$ over $s^2mj>A/d$, first in $s$.
Partial summation therefore gives the coefficient of the smooth
cutoff at $m/d$, $(m,d)=1$, $d\le2B$, as
$\gamma_B(m/d)=C_d S(m,mp;d)$ with
\[
 C_d=d^{-2}\left(\prod_{\ell\mid d}(1-\ell^{-2})^{-1}
                   +O(\sqrt{d/B})\right),\qquad |C_d|\ll d^{-2}.
\]
In particular $C_d$ is independent of $p$ on the prime interval.
For use in the next section it helps to keep the cutoff exact.
Combining the last two Euler factors before expanding gives
\begin{equation}\label{eq:exactscalar}
 d^2 C_d=\sum_{\substack{u,q\ge1\\(q,d)=1}}
       \frac{\mu(q)}{u^2 q^2}\,\psi(du^2q/B).
\end{equation}
Here $\mu$ is the M\"obius function. We will approximate these
coefficients only in terms where the frequencies agree.
For any compatible system $A$ of unit residues, put
\[
 \gamma_A(a/d)=\frac{S(a,aA;d)}{d^2}
       \prod_{\ell\mid d}(1-\ell^{-2})^{-1},\qquad \gamma_A(0)=1,
\]
where $aA$ uses the residue of $A$ modulo $d$. Extend $\gamma_A$ to
$\mathbf Q$ by periodicity, and let $\mu_A$ put mass
$|\gamma_A(\beta)|^2$ at $|\beta|$ for each nonzero rational $\beta$.

Let $A_p$ have all local coordinates equal to $p$ except
the $p$-adic coordinate, set equal to one. Thus we recover the
complete coefficients at every $d<p$.
Weil's inequality~\cite[Corollary~11.12]{IK} gives
$|\gamma_A(m/d)|\ll\tau(d)d^{-3/2}$.

\subsection{What equal frequencies predict}
For $y=(1+\cos\phi)/2$ we have $w^2=16py(1-y)$ and
$w^2|d\phi|/(2\pi p)=\sigma(y)|dy|$. Write
$b_1(y)=64\pi^2y(1-y)$. The two expressions to compare with
the trace sum, first smoothed and then cut off, are
\begin{align}
 M_p^{\rm diag}(z)&=c^{-1}\int_0^1\sigma(y)
    \sum_{\beta\in\mathbf Q\setminus\{0\}}|\gamma_{A_p}(\beta)|^2
           e^{-zb_1(y)\beta^2/c}\,dy,\label{eq:sharp-complex-heat}\\
 F_x^\#(A)&=x^{-2}\int_0^1\sigma(y)
    \sum_{\beta\in\mathbf Q\setminus\{0\}}|\gamma_A(\beta)|^2
          1_{\{b_1(y)\beta^2\le x^2\}}\,dy .\nonumber
\end{align}
Indeed a mode $\beta$ in the angle sum contributes the factor
$e^{-2\pi^2z w^2\beta^2/T}$ after linearizing the angle. Squaring
explains the factor $64\pi^2$.
Both $W_\#(v)=2\int_0^1\sigma(y)1_{\{b_1(y)v^2\le1\}}\,dy$ and
its Gaussian analogue are $O(\min(1,v^{-3}))$ for $v>0$, by
integration near $0$ and $1$. Summing over positive numerators
$m$ with $v=m/(xd)$ bounds either normalized contribution by
\begin{equation}\label{eq:denominator-bound}
 \ll \tau(d)^2\min\{x,(d^2x)^{-1}\}.
\end{equation}
This gives absolute convergence and $O(\log^3(2/x))$ for both
models by the divisor-square mean bound.

\section{When two frequencies are close}\label{sec:four}

Squaring the sum over pairs brings in four denominators.
A shared prime makes it harder to sum over the first denominator.
We will show that the quadruples for which these primes are
expensive are sufficiently rare. This lets us pass $b=1/3$.
Choose $1/4\le b\le.351$ and put
\[
 D=X^b,\qquad H=D^2/\sqrt X,\qquad J=D^4/X.
\]
In the proof, $X^{O(e)}$ allows a fixed multiple of an arbitrarily
small positive parameter $e$. Constants may depend on it.

\begin{lemma}\label{lem:four-cost}
Take $d_i=D X^{O(e)}$, $0<|A_i|\le X^{O(e)}$,
$(A_i,d_i)=1$, and
\[
 h=A_1d_2-A_2d_1,\qquad 0<|h|\le H X^{O(e)}
\]
and likewise $h'$ for $3,4$. The second pair enters when we expand the square. For each pair use the product
of $C_{d_i}S(A_i,A_i n;d_i)$
for its two entries. Allow an additional complex weight of size
$X^{O(e)}$ with total variation $X^{O(e)}$ in $d_1$ for fixed
$A_1,A_2,h$ (include interval restrictions by extension by zero), where $d_2=(h+A_2d_1)/A_1$.
The additional weight $W$ is independent of $n$. In other words,
we estimate
\[
 \frac1X\sum_{X<n\le2X}\left|
 \sum_{A_1,d_1,A_2,d_2} W(A_1,d_1,A_2,d_2)
 \prod_{i=1}^2 C_{d_i} S(A_i,A_i n;d_i)\right|^2.
\]
Sum over all pairs
satisfying the size and coprimality conditions, allowing the weight
to vanish. The constants implicit in $O(e)$ are fixed before $e$
is chosen. For $e$ sufficiently small, the displayed average is $O(X^{-4b-\xi})$ for some
$\xi>0$.
\end{lemma}

\begin{proof}
Majorize the interval by a smooth nonnegative function of $n/X$
of fixed compact support. Open the square and apply Poisson summation
in $n$. Every frequency difference $\alpha$ gives the sum over
$k\in\mathbf Z$ of $\widehat\varphi(X(k-\alpha))$, with $\varphi$
the majorant, after normalization by $X$. For the zero Poisson term the bound is
$X^{O(e)} DH D^{-6}=X^{-3b-1/2+O(e)}$. Indeed the number of pairs
at gcd of size $G$ is $O(X^{O(e)}DH/G)$, the overlap per frequency
is $O(X^{O(e)}G)$, and Parseval and Weil give $O(X^{O(e)}D^{-6})$
per pair. To see the counts, for $g=(d_1,d_2)\asymp G$
choose $d_1/g$ and $h/g$ and sum over $g$. For a frequency
of reduced denominator $q$, put $l=[d_1,d_2]$. Then $l/q\mid g$,
since at primes with unequal exponents the numerator is a unit.
Once $l/q\ll G$ is chosen, $d_1,d_2$ divide the known $l$.
Finally, the coefficient mass is the period mean of the squared
product, bounded using $|S(A_i,A_i n;d_i)|\le\tau(d_i)\sqrt{d_i}$.
We absorb divisor bounds and logarithms in $X^{O(e)}$.

\subsection*{Using the product of the denominators}

Write $P=d_1d_2d_3d_4$ and $Q=[d_1,d_2,d_3,d_4]$. Use the full
denominator $P$ for the nonzero Poisson frequencies. Thus the new
numerator $j$ is a multiple of $P/Q$. This convention is useful
because every prime shared by two denominators now divides $j$.
Open the Kloosterman sums in the form
\[
 S(A_i,A_i n;d_i)=\sum_{x_i\bmod d_i}^*
 e_{d_i}(nx_i+A_i^2\bar x_i).
\]
With signs $\delta_i=+,-,-,+$ in order, the contribution at $j$,
apart from the original weights, is $\widehat\varphi(-Xj/P)$ times
\begin{equation*}
 \sum_{\substack{x_i\bmod d_i\ {\rm units}\\
       \sum_i\delta_i x_i P/d_i\equiv j\bmod P}}
       e\left(\sum_i\frac{\delta_i A_i^2\bar x_i}{d_i}\right).
\end{equation*}
Before imposing units the map has image of order $Q$ and fibres
of size $P/Q$. Thus the sum of the absolute bounds for $j\ne0$ is
$O(P/X)$ per quadruple by rapid decay. After inserting the four
scalars and counting the two pairs this gives
\[
 X^{O(e)}(DH)^2 JD^{-8}=X^{-4b+6b-2+O(e)}.
\]
This suffices for $b<.333$. Henceforth $.333\le b\le.351$.
We have to save more than $6b-2\le .106$ relative to this count.

Put $Z=X^{.109}$. We can restrict to
\[
 J/Z\le |j|\le J X^{O(e)},\qquad
 (d_3,d_4)\le Z,\qquad ([d_1,d_2],[d_3,d_4])\le Z.
\]
The small numerators cost $O(J/Z)$ per quadruple by the same
fibre count, and the upper truncation follows by rapid decay.
A common divisor $g>Z$ of $d_3,d_4$ divides $h'$, so the number
of such pairs is at most $X^{O(e)}DH\sum_{g>Z}g^{-2}$.
For the last restriction fix $d_3,d_4$. A common divisor above
$Z$ can be written $f_1f_2\mid[d_3,d_4]$ with $f_i\mid d_i$ for
$i=1,2$. There are $X^{O(e)}$ choices. Count $d_1$ first and
$d_2$ in an interval of length $HX^{O(e)}$. The proportion is
at most $X^{O(e)}/(f_1\min(f_2,H))\le X^{O(e)}/Z$ since $H>Z$.

\subsection*{Local phases and their periods}

Let $P_1=d_1d_2$, $P_2=d_3d_4$ and
\[
 F=h^2P_2^2+h'^2P_1^2,\qquad
 F/P=\sum_i A_i^2P/d_i^2-2A_1A_2P_2-2A_3A_4P_1 .
\]
For rational $z$ write $\eta_\ell(z)$ for $e$ applied to the
$\ell$-primary component of $z\bmod1$, so $e(z)=\prod_\ell\eta_\ell(z)$. At $\ell\nmid j$ at most one denominator is divisible
by $\ell$. If it is $d_i$, the local congruence fixes
$x_i\equiv\delta_i j(P/d_i)^{-1}$ modulo the $\ell$-part of $d_i$.
Its phase is $\eta_\ell(F/(jP))$. Consequently, subject to
no sharing outside $j$, the sum over the $x_i$ above is exactly
\[
 e(F/(jP))\prod_{\ell\mid j}L_\ell,\qquad
 L_\ell=\sum_{\substack{x_i\ {\rm local\ units}\\
             \sum_i\delta_i x_i/d_i-j/P\ \in\mathbf Z_\ell}}
 \eta_\ell\left(\sum_i\frac{\delta_i A_i^2}{d_i x_i}
                         -\frac F{jP}\right).
\]
Here $x_i$ runs modulo the $\ell$-part of $d_i$, using any unit
lift (one choice for a trivial modulus). In particular the local
inverses in this formula are taken in $\mathbf Z_\ell$.

Fix the four numerators and $h,h'$. Along $A_1d_2-A_2d_1=h$
the integral solutions form one affine progression in a parameter
$z$ with primitive direction $(A_1,A_2)/\gcd(A_1,A_2)$, where the
denominator denotes the positive gcd. We will complete in $z$.
At $\ell^r\parallel |j|$, order the two valuations in the first
pair as $A\ge B$ and in the second as $C\ge E$. These capital
letters are local exponents, independent of the scalar cutoff.
Write
\[
 S=A+B+C+E,\quad M=\max(A,C),\quad U=\min(A,C),\quad
 w=S-M=B+E+U.
\]
The local fibre bound gives $|L_\ell|\le\ell^w$ and requires
$r\ge w$. If the largest valuation is unique and positive, the
corresponding term in the congruence forces $r=w$.
If all valuations are zero we just have
$L_\ell=\eta_\ell(-F/(jP))$.

\emph{Residue classes for the first pair.} For fixed $d_3,d_4$, we claim that the valuation conditions and
$L_\ell$ can be fixed using at most
\[
 O\bigl(\ell^{t-A_*+v_\ell(A_1A_2)}\bigr)
 \quad\text{classes of }z\bmod\ell^t,\qquad
 A_*=\min(A,r+1),\quad t=\min(A,r)+r .
\]
If a valuation exceeds $r$ we prescribe only that it is at least
$r+1$. In that case it is the unique maximum. The count follows
by imposing divisibility on the varying denominator of larger
valuation, since either step divides $A_1A_2$ in absolute value.
For $M\le r$ the modulus fixes the exact valuations. Under such
a change the relative changes of the varying denominators are
multiples of $\ell^r$. The terms $x_i/d_i$ and $1/(d_ix_i)$ are
unchanged modulo $\mathbf Z_\ell$, as is $j/P$ since $S\le2r$.
Each term $P/d_i^2$ has valuation at least zero since $S\ge2M$
(a unique positive maximum would force $r=S-M<M$ if $S<2M$).
Its change therefore has valuation at least $r$. This proves
the claim in this case.

Suppose $d_s$ has valuation $M>r$. Put
\[
 c_0=j/\prod_{i\ne s}d_i,\qquad V=\sum_{i\ne s}\delta_i x_i/d_i .
\]
Then $c_0$ is a unit, and $\delta_s x_s=c_0-d_sV$ is the unique
solution modulo $\ell^M$. Combine the $s$ term with the corresponding
term of $F/(jP)$ before reducing the phase. The result is
\[
 \frac{A_s^2}{d_s}\left(\frac1{c_0-d_sV}-\frac1{c_0}\right)
       =\frac{A_s^2 V}{c_0(c_0-d_sV)} .
\]
Every other denominator has valuation at most $r$. Thus $c_0$
is fixed modulo $\ell^r$ and $V$ modulo $\mathbf Z_\ell$.
If $d_s$ varies, its change is a multiple of $\ell^{2r}$.
So $d_sV$ is fixed modulo $\ell^r$ and the displayed expression
modulo $\mathbf Z_\ell$. For $i\ne s$ the remaining terms
$P/(jd_i^2)=d_s/(c_0d_i^2)$ are fixed modulo $\mathbf Z_\ell$
by the same bounds. The two cross terms divided by $j$ are fixed
there as well. This proves the claim without summing over the
actual size of $M>r$. Indeed, when the large denominator varies,
its prescribed divisibility by $\ell^{r+1}$ is visible modulo
$\ell^{2r}$. The remaining valuations are at most $r$ and their
sum is $r$. In particular, replacing $d_s$ by a denominator
of a different valuation above $r$ leaves the number of choices
of $x_s$ equal to one for each fixed choice of the other units.
This is why no factor counting possible maxima is needed.

\subsection*{Counting the local costs}

Let $j_0$ be the product of the primes of exponent one in $|j|$
at which all denominators are units and
$\ell\nmid 2hh'\prod_i A_i$. Put $m=|j|/j_0$. For each fixed
$j$ there are $X^{O(e)}$ ways to choose the local cases, including
the assignment of the ordered valuations to the denominators:
there are only $O((r+2)^4)$ choices at each prime. We give the
costs at primes of $m$. All products of factors bounded by a fixed
constant per prime are absorbed into $X^{O(e)}$.

For each case first count $h,h',d_3$ (with $d_4$ then determined).
At each prime impose $\ell^B\mid h$, $\ell^E\mid h'$ and
$\ell^U$ dividing the specified larger member of the fixed pair
(in valuation). The combined saving relative to $H^2D$ is
$\prod_{\ell\mid m}\ell^{-w}$ up to $X^{O(e)}$. We use two extra
divisibilities when $r=1$ and $w=1$:
\begin{itemize}
\item If $A=0$, then $E=1$. Require also one factor $\ell$ in
the larger member of the fixed pair, since $U=0$.
\item If $A=1$ and $C>1$, require $\ell^2$ there in place of $\ell$.
\end{itemize}
Each gives a further saving $\ell^{-1}$. To justify multiplying
these densities, the modulus for the fixed pair is at most
$(\prod\ell^U)^2\prod\ell^E\le Z^3<D$ by the two gcd restrictions.
Here $\prod\ell^U$ divides the gcd of the two least common
multiples and $\prod\ell^E$ divides $(d_3,d_4)$. The extra power
when $A=0$ comes from $E=1$ and when $A=1$ from doubling $U=1$.
For fixed $h'$ parameterize the second pair by its primitive
direction as above. The congruences give a single progression
when consistent, with possible loss at most $|A_3A_4|$.
\emph{The case $r=1$, $w=0$.} The counts for $h,h'$ use that both are nonzero. If $r=1$ and
$w=0$ at a prime of $m$, all four denominators are units there.
Assign this prime to $h$ or $h'$ if it divides one, gaining
$\ell^{-1}$. The remaining such primes divide $2\prod A_i$,
whose product costs only $X^{O(e)}$.

Multiply the density by the bound on $|L_\ell|$ and call the
result $b_\ell$, omitting the harmless small-numerator factors.
Thus $b_\ell\le1$.

\emph{The case $r=w=M=1$.} Here
exactly two denominators are divisible by $\ell$. Their local
sum is, up to a phase, of the form
\[
 \sum_{x\ne 0,c_1} e_\ell(a_1/x+a_2/(c_1-x)),
 \qquad a_1a_2c_1\ne0\bmod\ell ,
\]
after rescaling the two variables in their linear congruence.
Here $e_\ell$ is the ordinary additive character of the finite
field. The two poles are simple, so the Weil bound gives
$O(\sqrt\ell)$, also obtained by putting $y=x/(c_1-x)$ and using
the Kloosterman bound. In this case $b_\ell\ll\ell^{-1/2}$.

Put $m_*=\prod_{\ell^r\parallel m,\ r\ge2}\ell^r$. The two bounds
needed below are
\[
 \prod_{\ell\mid m} b_\ell\ell^{t-A_*}\ll X^{O(e)}\sqrt{m m_*},
 \qquad
 \prod_{\ell\mid m} b_\ell\ell^{-A_*}
        \ll X^{O(e)}\sqrt{m_*/m}.
\]
For $r\ge2$ these are the immediate inequalities $t-A_*\le r$
and $-A_*\le0$. For $r=1$ the exponents of the two local factors
are at most the following, up to constants and the primes already
charged to $2\prod_i A_i$.
\[
\begin{array}{c|rr}
 & b_\ell\ell^{t-A_*} & b_\ell\ell^{-A_*}\\ \hline
 A>1 & 0 & -2\\
 A=1,\ C>1 & 0 & -2\\
 A=1,\ C\le1 & 1/2 & -3/2\\
 A=0 & 0 & -1
\end{array}
\]
In the first row $t=A_*=2$. The second uses the extra divisibility,
the third the two-pole bound, and the last the extra divisibility
or the condition on $hh'$.

\subsection*{Completion and summation}

Use the prescribed residue classes for primes of $m$. Outside
$j$ forbid primes shared by two denominators. Within the first
pair such primes divide $h$, and across pairs they divide $d_3d_4$.
Thus inclusion--exclusion costs only $X^{O(e)}$ choices, each
giving linear congruences. Check the fixed pair directly and
impose $(A_i,d_i)=1$ in the same fashion. For the two varying
coefficients use \eqref{eq:exactscalar} and expand
$1_{(q,d)=1}=\sum_{f\mid(q,d)}\mu(f)$. The sum of the absolute
scalar weights is bounded since $\sum_{u,q}\tau(q)/(u^2q^2)<\infty$.
The cutoff has uniformly bounded variation on each progression.
All remaining steps are units modulo $j_0$: any condition requiring
a prime of $j_0$ to divide a denominator has no solutions.

At a prime of $j_0$ the phase in $z$ is a unit multiple of
$h^2P_2/P_1+h'^2P_1/P_2$. The roots of $P_1$ are distinct,
the poles simple, and the polynomial part quadratic even with
a linear twist. The complete sum is $O(\sqrt\ell)$ by
\cite[Theorem~1.1]{CochranePinner}. The unit restrictions exclude
exactly the poles. Completing each progression by finite Fourier
inversion and multiplying over the primes costs
\[
 X^{O(e)}\left(\sqrt{j_0}+
        \frac{D}{\sqrt{j_0}\prod_{\ell\mid m}\ell^t}\right)
\]
per class, also valid for $j_0=1$. Here we used the progression
length bound $1+X^{O(e)}D/\prod\ell^t$ and absorbed the first
term of that length into $\sqrt{j_0}$.

On $|j|\asymp L$, partial summation costs $X^{O(e)}(1+J/L)$.
Indeed the real phase $F/(jP)$ has size $O(X^{O(e)}J/L)$ and
boundedly many monotonicity intervals, since $h,h'$ are fixed
and $P_1$ is quadratic. The Poisson weight, the normalized powers
of the denominators and the given weight satisfy the required
variation bounds. The density estimates used above are counts over the
outer variables, uniform in the subsequent bounds for each
progression. Combining the two product estimates, the cost
for fixed $j$, after extracting $X^{O(e)}H^2D^{-8}$ and before
partial summation, is at most
\[
                \sqrt{m_*}\left(\sqrt L+D/\sqrt L\right).
\]
The mean of $\sqrt{m_*}$ on this block is $O_\varepsilon(L^\varepsilon)$:
indeed, summing over squarefull divisors gives
\[
 \sum_{|j|\asymp L}\sqrt{m_*}
 \ll L\sum_{\substack{s\le 2L\\s\ {\rm squarefull}}}s^{-1/2}
 \ll L\log(2L),
\]
by writing $s=u^2v^3$ with $v$ squarefree. On a block the
variation factor absorbs $L$ at a cost $O(JX^{O(e)})$.
Dividing by the original absolute estimate and summing gives
\[
 X^{O(e)}
 \left(Z^{-1}+\frac{\sqrt J}D+\sqrt{Z/J}\right).
\]
The three savings in the exponent are $.109$, $1/2-b$ and
$2b-1/2-.109/2$. After subtracting $6b-2$ all three margins
decrease with $b$. At $b=.351$ they are $.003$, $.043$ and
$.0415$, respectively. Take $e$ small enough that all combined
losses in $X^{O(e)}$ cost less than $.003$ in the exponent.
This proves the lemma.
\end{proof}

\section{The smooth estimate}\label{sec:heat}

A sharp cutoff can be recovered by Fourier inversion if we keep
a short interval of imaginary parts in the heat transform.
We claim there are $r,\xi>0$ such that
\begin{equation}\label{eq:complex-first}
 \E_X|M_p(z)-M^{\rm diag}_p(z)|\ll X^{-\xi},
 \qquad \Re z=1,\quad |z|\le X^r .
\end{equation}
The average is of the absolute difference at each $z$. It does
not contain a supremum over $z$.

\subsection{Truncating the class-number series}
Put $R=|z|$. Use the ordinary square for the transform
in \eqref{eq:odd-heat} and the absolute square for errors.
For the cutoff $F_B$, subtract $2\pi\gamma_B(0)we^{-z/(2T)}$
from $\mathcal D_{z/T}(F_B)$. This only changes its first sine,
which $\Pi$ removes. We use
\[
 B=\begin{cases}
 X^{1-b-1/100},& b\ge1/4,\\
 X^{b+1/4},&b<1/4,
 \end{cases}
 \qquad D_+=X^{b+\omega},\quad
 W_0=\begin{cases}
 X^{b+\nu},& b\ge1/4,\\
 X^a,&b<1/4 .
 \end{cases}
\]
Choose small fixed $\nu>0$, then sufficiently small $\omega>0$
with $\omega+\nu<\min(a,b)$, and finally $r>0$ sufficiently small so that $3\omega+r<a$.
When $b<1/4$ take $\nu<2a-1/2$ as well.
Throughout, bounds $R^C$ involve only fixed powers. In mean
squares over primes we can lose $X^\varepsilon$ for logarithms,
with $\varepsilon$ arbitrarily small.

The average squared angular error from truncating $F$ at $B$,
after first-sine projection and division of the square by $c$,
decays as a power of $X$. For $b<1/4$ the cost is $O(X^\varepsilon/(Bc))$.
Indeed Mellin inversion for $F_B$ shifts the series
$L(1+s,\chi)\sum c_t(n)n^{-1-s}$ to $\Re s=-1/2$, crossing
the residue $F(t)$ from $\widehat\psi$. The finite factor costs
$O_\varepsilon(X^\varepsilon)$ since $\sum_{ge\mid l}g^{-1/2}
\ll_\varepsilon X^\varepsilon$. Cauchy--Schwarz and rapid Mellin
decay bound the squared error by $O(X^\varepsilon/B)$ times
$\int_{\mathbf R}|L(1/2+iv,\chi)|^2(1+|v|)^{-10}\,dv$.
The latter has mean $O(X^\varepsilon)$ over primes and traces,
with trace weight $X^{-1/2}$. Fix $t$ and the square factor $l$.
Each fundamental $|d_0|\le8X/l^2$ determines $p$.
Cauchy--Schwarz and Heath--Brown's fourth moment
\cite[Theorem~2]{HeathBrownReal} bound the sum over $d_0$ by
$O_\varepsilon((X/l^2)^{1+\varepsilon}(1+|v|)^2)$. Sum over $l$
and $O(\sqrt X)$ traces, then divide by the prime count.
For the transfer, the absolute square for the odd
kernel is independent of $\Im z$ by sine orthogonality. At real
time the positive Gaussian majorant has bounded integral and sum
over traces $O(\sqrt X)$, by angular spacing. This transfers
the grid bound to the angular norm.

For $b\ge1/4$ we need the functional equation instead.
Set $D_t=4p-t^2$. Substituting divisors gives
$C_t(s)=l^{1-2s}C_t(1-s)$ for $C_t(s)=\sum c_t(n)n^{-s}$.
Thus the odd quadratic functional equation for $L(s,\chi)C_t(s)$
has conductor $D_t$. In the Mellin integral above shift past
$s=-1$, apply the functional equation and replace $s$ by $-s$.
This gives
\[
 F(t)-F_B(t)=(D_t/\pi)^{-1/2}\sum_{n\ge1} b_t(n)
 \mathcal J(\pi nB/D_t),\quad
 \widehat{\mathcal J}(s)=-\widehat\psi(-s)
 \frac{\Gamma((1+s)/2)}{\Gamma(1-s/2)}.
\]
The kernel and its logarithmic derivatives are bounded at zero
and rapidly decreasing at infinity by contour shifts.
We need the sum of absolute coefficients, not the largest one.
The finite convolution in Section~2 gives
\[
 \sum_{n\le Y}|b_t(n)|\le Y\sum_{gu\mid l}(gu)^{-1}
    \ll_\varepsilon YX^\varepsilon .
\]
Apply this on dyadic intervals to the dual sum. Its contribution
is $O(X^\varepsilon\sqrt{D_t}/B)$ per trace, also when $D_t<B$
by rapid decay. On $w<W_0$ only $D_t\ll W_0^2$ matter, up to a
negligible Gaussian tail. Thus the error is $O(X^\varepsilon W_0/B)$.
The sum of the positive kernels is $O(W_0)$ by counting traces
within each multiple of $1/\sqrt T$ of the given angle.
The angular length is $O(W_0/\sqrt X)$.
The squared edge cost relative
to $c$ is
\[
 X^\varepsilon W_0^5/(B^2X^{3/2}c)
     =X^{9b-3.48+5\nu+\varepsilon}.
\]
In the interior the dual denominators are at most
$X^{1+\varepsilon}/B<\sqrt X$, so the large sieve costs $O(X)$.
For clarity, on $w\asymp W$, $H_0=W/X^a$, the squared coefficient
before opening a Kloosterman sum is
$O(X^\varepsilon/(Bd^3))$. To verify this, freeze $D_t$ at $w^2$.
The Fourier expansion is valid here because rapid decay lets us
first restrict to $n\le X^{1+\varepsilon}/B<p$, then extend the
coefficient sum again with negligible error. The scalar coefficient is
\[
 \frac{(w^2/\pi)^{-1/2}}{\varphi(d)}
 \sum_n h_d(n)\mathcal J(\pi nB/w^2).
\]
The square-variable expansion in Section~2, summed first over
that variable, bounds this by
$O_A(B^{-1/2}d^{-3/2}(1+dB/w^2)^{-A})$, also for fixed logarithmic
derivatives in $w$. At $d=1$ shift the Mellin line to
$\Re s=\varepsilon$. The only pole crossed, at $1/2$ from
$\zeta(2s)$, is canceled by $\widehat{\mathcal J}(1/2)=0$.
The bound there is $O(X^\varepsilon/w)$, so the zero frequency
multiplied by $w$ has squared angular norm $O(X^{-1+\varepsilon})$.
For the nonzero frequencies use the block calculation below
with the displayed scalar in place of $C_d$. There are at most $d$ units in the expanded sum,
the Gaussian numerator count costs $O(d/H_0)$ in the period
mean, and the angular factor including the length of the
$s$-interval is $O(W/\sqrt X)$. Summing gives relative cost
$O(X^\varepsilon X^b/B)$, a power saving. In fact $d^{-3}d(d/H_0)=1/(dH_0)$, and
$W/(\sqrt X H_0 c)\asymp X^b$. The zero mode costs
$O(X^{-1+\varepsilon}/c)$ by the canceled Mellin pole. These
estimates use $W_0\ge X^{b+\nu}$ so the conductor expansion
has small parameter $O(X^{-\nu})$. No comparison with a longer
cutoff is necessary.

\subsection{Approximating the angle sum}
Put $\chi_X(\phi)=\chi_0(X^\omega w/\sqrt X)$ for a smooth
function taking values in $[0,1]$, zero up to one and one from two
onwards. The projected sum
at cutoff $B$ can be replaced by
\[
 V_z=2\pi w\chi_X(\phi)
     \sum_{d\le D_+}\sum_{\substack{m\ne0\\(m,d)=1}}
       \gamma_B(m/d)e(ms/d)e^{-2\pi^2 z w^2(m/d)^2/T}
\]
with $\E_X\|\mathrm{error}\|_{\rm ang}^2/c\ll X^{-\xi_1}$
for some $\xi_1>0$. In all estimates below choose the power of $R$ first, then
decrease $r$ to absorb it in the strict power margins. For
example, in the interior one can require $R^2\log^3 X=o(X^\nu)$.
We detail the estimates because a bound only at real time would
not supply a rate for the last weight.

\paragraph{Near the ends.} For $w<W_0$ and $b\ge1/4$, put
$L_p=\sqrt p/T$, $y=(2\sqrt p-t)/L_p$, $\eta=\sqrt T\phi$
and $Q_T(y)=\sqrt T\arccos(1-y/(2T))$ near $\phi=0$.
After dividing by $\sqrt{2\pi T}$ the odd kernel is, up to
negligible tails, the difference of the two Gaussians
$z^{-1/2}\exp(-(Q_T(y)\pm\eta)^2/(2z))$. Multiply by a smooth
cutoff in $y/T$ equal to one up to $1/4$ and zero from $1/2$,
and extend by zero for $y<0$. Reflect for the other endpoint.
Their absolute values
decay at width $R$ because $\Re(1/z)=R^{-2}$.
Near zero $Q_T(y)=\sqrt y\,q(y/T)$ with smooth $q$.
Oddness in $Q_T$ bounds derivatives of orders $j=0,1,2$
by $O((R+1+\eta)^C y^{1/2-j})$ for $0<y\le1$. For $y\ge1$,
the substitution $v=Q_T(y)\asymp\sqrt y$ bounds every required
derivative integral by a fixed polynomial in $R+1+\eta$.
For $|\xi|\ge1$ split at $1/|\xi|$ and integrate twice
by parts above that point. The Fourier transform is bounded by
$(1+|\xi|)^{-3/2}$ with this polynomial loss. The other periodic images
are negligible since $R\log X=o(\sqrt T)$. Here are the details of the average at this edge.
Write $L=X^{1/2-2a}$. Let $2\sqrt p$ move through intervals
$z_0+vL$, $0\le v\le1$, each containing $O(N)$ integers in the
$p$ variable, $N\asymp\sqrt X L$. Apply Poisson summation on the
trace grid. The zero mode cancels the subtracted sine by integrating
in $\theta_t$ with $|dt|=2\sqrt p\sin\theta_t\,d\theta_t$.
For $\beta=m/d\ne0$, $d\asymp D'$, $1+L|\beta|\asymp U$,
the Fourier weight, apart from $L_p\sqrt{2\pi T}$, is
$e(\beta(z_0+vL))$ times the transform at $L_p\beta$.
It costs $O((R+1+\eta)^C U^{-3/2})$ and one $v$ derivative
costs one more factor $U$. Indeed $\partial_v\log T$ and
$\partial_v\log L_p$ are $O(X^{-2a})$ while differentiating the
phase costs $O(U)$. This follows by the same integrations
for $y$ times the kernel and its logarithmic $T$ derivative.

Freeze $v,\eta$ and open the Kloosterman sums as in
Section~\ref{sec:four}. For coefficients supported on two
intervals of length $M\asymp dU/L\gg1$ and unit numerators,
\[
 \sum_{u\bmod d}^*\left|\sum_m A_m e_d(m^2\bar u)\right|^2
 \ll_\varepsilon d^\varepsilon(dM+M^2)\max_m |A_m|^2.
\]
Indeed the Ramanujan sum is bounded by
$\sum_{q\mid(d,m^2-m'^2)}q$ and $m'^2=m^2\bmod q$ gives at
most $O_\varepsilon(d^\varepsilon)$ unit classes.
The additive large sieve~\cite[Theorem~1]{MontgomeryVaughan}
at frequencies $u/d$ costs $N+(D')^2$. On an interval of unit
length $\sup|g|^2\ll\|g\|_2^2+\|g\|_2\|g'\|_2$,
so unfreezing $v$ costs $U$. Including $|C_d|^2$ gives a squared
sum over the integer interval bounded, up to
$R^C X^{O(\nu+\varepsilon)}$, by
\[
 (N+(D')^2)(D')^{-1}\bigl((LU)^{-1}+L^{-2}\bigr).
\]
Sum dyadically for $U\gg\max(1,L/D')$ up to a large fixed
power of $X$ (the remaining tail follows by absolute convergence).
Use $d\phi=d\eta/\sqrt T$ and $\eta\ll X^\nu$. The relative
cost on averaging and dividing by $c$ is at most
\[
 R^C X^{1-5a+O(\nu+\varepsilon)}
 \frac{(1+(D')^2/N)\min(1,D'/L)}{D'L}
 \ll R^C X^{O(\nu+\varepsilon)}(X^{-a}+D'/X^{1/2+a}).
\]
Here $X^{1/2-2a}\ge1$ as needed, and $B/X^{1/2+a}=X^{-.01}$.
For $b<1/4$, the angular spacing bound and
$|G_{z/T}|\le R^{1/2}G_{R^2/T}$ give a pointwise bound
$O(R^C X^\varepsilon\sqrt T)$ on the edge, including the
subtracted sine. Indeed the count within angle $v$ is
$O(1+W_0v+\sqrt X v^2)$ and $\sqrt X/T\le1$.
The relative squared integral is $O(R^C X^\varepsilon X^{-b})$.

\paragraph{Away from the ends.} Use Taylor expansion on
$|(t-s)\sqrt T/w|\le R\log X$. If $q=(t-s)\sqrt T/w$, then
$\sqrt T(\theta_t-\phi)$ starts with $-q$, and the degree-$j$
coefficient is $O_j((\sqrt X/(w\sqrt T))^{j-1})$ by differentiation
of the arccosine. The variation of $D_t/w^2$ from one has the
same small parameter times $O(|q|+q^2)$, so this also justifies
the expansion of the dual coefficient used above. The small parameter is $\sqrt X/(w\sqrt T)\ll X^{-\nu}$.
Taylor's formula to fixed order $N$ thus costs
$O_N(w X^{-N\nu+\varepsilon}R^{C_N})$ in the summed remainder:
the window has $O(1+wR\log X/\sqrt T)$ samples and $w\ge\sqrt T$
up to a constant. The complement is negligible by the Gaussian
bound and monotonicity of the angle on each side of the center.
Choose $N\nu>3$ before taking $r$ small. The exact integral at
zero frequency cancels the subtracted sine. Fourier transformation
of each polynomial correction gives the real-frequency Gaussian
decay of $V_z$ times a polynomial in $w\beta/\sqrt T$ and powers
of $z$, with at least one factor $X^{-\nu}$.
First derivatives in the scaled Gaussian parameter cost only
another fixed power of $R$.

To check the block estimate put $H_0=W/X^a$ on $w\asymp W$.
Fix $s$ and open the Kloosterman sum in the prime variable.
The possible integers $n$ with $4n-s^2\asymp W^2$ lie in an
interval of length $N_0\ll W^2$. Freeze the Gaussian parameter
$w^2X^{2a}/(W^2 T)$ in a compact positive interval. The supremum
estimate above removes this restriction, costing at most $R^C$.
For the dual kernel also freeze $w/W$ and take first and mixed
derivatives for the two variables. For $D'\le\sqrt X$ the integral
in $|s|\le3\sqrt X$ of the squared sum of modes $e(ms/d)$ is
bounded by $O(\sqrt X)$ times its period mean, which is
$O((d/H_0)\min(1,(d/H_0)^2))$ by the Gaussian.
The large sieve costs $N_0+(D')^2$. Multiply by the bound $d$ for the number of units,
$|C_d|^2\ll d^{-4}$ and the angular factor $O(W/X)$, sum over
$d\asymp D'$ and divide by the prime count and $c$. This gives
\[
 R^C X^\varepsilon
 \frac{(N_0+(D')^2)\sqrt X}{X^{1+a}D'}
          \min(1,(D'/H_0)^2).
\]
For $D'>\sqrt X$ use the Ramanujan sum bound above at each $s$
with $M=d/H_0$ and Gaussian tails. This costs $O(d^{2+\varepsilon}/H_0)$
before the scalar. The same integration and large sieve give
$O(R^C X^\varepsilon B/X^{1/2+a})$.
Use $N_0\asymp X$ above $D_+$ to save at least $X^{-\omega}$
in the first bound before losses. With $N_0\ll W^2$ the first
bound is $O(R^C X^\varepsilon(W/\sqrt X+X^{-a}))$.
This removes the bands $W\ll X^{1/2-\omega}$ and pays for all
corrections on the remaining bands by their squared prefactors.
The first sine of $V_z$ is negligible by integration by parts:
$\sqrt X|\beta|\ge X^{a-\omega}$ while each derivative in
$s/\sqrt X$ costs $O(R X^{2\omega})$ against a weaker Gaussian.
This proves the claimed replacement. It also gives
$\E_X\|V_z\|_{\rm ang}^2/c\ll R^C X^\varepsilon$ from the same
block bounds. Cauchy--Schwarz therefore preserves a power saving
when passing to the bilinear square.

\subsection{Separating the frequencies}
For equal frequencies the angles removed by $\chi_X$ cost
$O(X^{-\omega+\varepsilon})$ after division by $c$.
Indeed for $w/\sqrt T\ge1$ the sum of the squared coefficients
against the Gaussian is $O(X^\varepsilon T/w^2)$ by Weil and
summation over denominators. For $w<\sqrt T$ periodicity gives
$O(\sqrt T/w)$. The omitted denominators cost
$O(X^\varepsilon/(D_+x))$ by \eqref{eq:denominator-bound}.
Replacing the scalar coefficient by its full value costs a
relative $O(\sqrt{D_+/B})$ on the retained terms, by Section~2.2.
The integral remaining is precisely $M_p^{\rm diag}(z)$.

In the bilinear square pair opposite frequencies by reflecting the
second one. The two Gaussian exponents both use $z$, not $\bar z$.
Put $u=s/\sqrt X$ and $v=p/X$. Each pair has phase
$e(\sqrt X u(\beta_1-\beta_2))$ and amplitude proportional to
$\chi_X^2\sqrt{4v-u^2}/v$ times
$\exp(-2\pi^2 z X^{2b}(4v-u^2)(\beta_1^2+\beta_2^2)/v^{2a})$.
Gaussian decay and integration by parts restrict us to
\[
 |\beta_i|\le X^{-b+\omega+\varepsilon},\qquad
 0<|\beta_1-\beta_2|\le X^{-1/2+2\omega+2r+\varepsilon}.
\]
Indeed each integration by parts costs $O(RX^{2\omega})$
and the omitted part can be made smaller than any power.
If $b<1/4$ there are no such pairs for sufficiently small
parameters by rational separation. Otherwise these are the pairs
of Lemma~\ref{lem:four-cost} with $e=\omega+r+\varepsilon$.
Indeed, writing $\beta_i=A_i/d_i$,
the first inequality and $d_i\le D_+$ force
$d_i=X^{b+O(e)}$, $0<|A_i|\le X^{O(e)}$ and the second bounds
the determinant by $HX^{O(e)}$. The variation bound holds also after one derivative in $v=p/X$.
To see this, differentiate the integral in $u=s/\sqrt X$:
the oscillatory argument is $\sqrt X uh/(d_1d_2)$,
of size $X^{O(e)}$, and logarithmic differentiation of the
Gaussian costs $O(R)$ against a weaker Gaussian. The cutoff
costs $X^{O(\omega)}$. Along the line with $h$ fixed the
logarithmic variations of $d_i$ cost $O(\log X)$.
Because the cutoff is already in the lemma, this step incurs no
coefficient replacement error. Apply the
lemma to both the integral and its $v$ derivative, then use the
same supremum bound in $v$ before setting $v=p/X$.
Restriction from integers to primes costs only a logarithm.
After taking the square root and dividing by $c$, this proves
\eqref{eq:complex-first}.

\section{Where the factor \texorpdfstring{$1/48$}{1/48} comes from}\label{sec:diag}

With the close pairs under control, we still have to show that
the equal frequencies give the right total. We will prove
\begin{equation}\label{eq:power-primes}
 \E_X|F_{p^{-b}}^\#(A_p)-1/48|^2\ll X^{-\xi_2}
\end{equation}
for some $\xi_2>0$. The proof works for every fixed $0<b<1/2$.

\subsection{Averaging the residues}
Think of $A$ as a random unit residue at each prime, with independent
coordinates and uniform reduction at every prime power. Here $a$
in a fraction $a/d$ denotes a numerator, not the cutoff exponent.
For $(a,d)=1$ put $Y_{a,d}=d^3|\gamma_A(a/d)|^2$. The change of
variable in the Kloosterman sum gives $S(a,aA;d)=S(1,a^2A;d)$.
The Chinese remainder theorem factors $Y_{a,d}$ over the primes
of $d$, with unit twists in the numerators. Its expectation is
a multiplicative function $g(d)$ independent of $a$. At a prime
$\ell$, additive orthogonality gives
\[
 g(\ell)=(1-\ell^{-2})^{-2}\left(1-\frac1{\ell(\ell-1)}\right),
 \qquad
 g(\ell^k)=(1-\ell^{-2})^{-2}\quad(k\ge2).
\]
Indeed, summing $|S(1,b;\ell^k)|^2$ over all $b$ gives
$\ell^k\varphi(\ell^k)$. At $k=1$ the term $b=0$ contributes one.
For $k\ge2$ the terms with $\ell\mid b$ vanish by summing over the
translates of a unit $u$ by multiples of $\ell^{k-1}$.
Thus $g$ is bounded and $g*\mu$ is absolutely summable:
the deviations at primes are $O(\ell^{-2})$, and the local
differences vanish above the second power.

We also need the mean over numerators at one prime with $A_\ell$ held fixed.
Define $w_A(d)=d^2\sum_{a\bmod d}^{*}|\gamma_A(a/d)|^2$, which is
multiplicative by the same factorization. Then
\begin{equation}\label{eq:local-short-mean}
 \sum_{k\ge1} w_A(\ell^k)\ell^{-k}=\frac{\ell}{\ell^2-1}.
\end{equation}
To see this, let $N_k$ count unit pairs $(u,v)$ modulo $\ell^k$
with $(u-v)(uv-A_\ell)\equiv0\pmod{\ell^k}$. Opening the square
gives $\ell^kN_k-\ell^{k+1}N_{k-1}$ for the sum of
$|S(a,aA;\ell^k)|^2$ over unit $a$ when $k\ge2$, and gives
$\ell N_1-(\ell-1)^2$ when $k=1$. With normalized Haar measure
on $\mathbf Z_\ell^2$, $\sum_{k\ge1}N_k\ell^{-2k}$ is the
integral of $v_\ell(u-v)+v_\ell(uv-A_\ell)$ over the unit pairs.
For each fixed unit $u$, either valuation is at least $j\ge1$
on a set of $v$ of measure $\ell^{-j}$. This gives
$\sum_{k\ge1}N_k\ell^{-2k}=2/\ell$. Summing the square identities
with weight $\ell^{-3k}$ and multiplying by $(1-\ell^{-2})^{-2}$
proves \eqref{eq:local-short-mean}.

\emph{The mean with selected residues fixed.}
Write
\[
 Z_x=\frac{\mu_A((0,x])}{x^2}
     =\frac2{x^2}\sum_{a\ge1}\sum_{\substack{d\ge a/x\\(a,d)=1}}
                   \frac{Y_{a,d}}{d^3}.
\]
When $d$ is of order $1/x$, only a bounded number of numerators
contribute. We use the mean over denominators for each such numerator.
Choose any integer $f\ge1$. Let $\E_f$ condition on all
coordinates at primes dividing $f$ and let $P$ be the product
of the distinct primes dividing $f$. Write $d=rm$, with $r$ composed of primes dividing $P$ and
$(m,P)=1$. For fixed $a$ and $r$ with $(r,a)=1$, the conditional
mean of $Y_{a,rm}$ is $g(m)$ times $Y_{a\bar m,r}$, where $\bar m$
is taken modulo $r$. The function $g(m)1_{(m,aP)=1}$ has mean
\[
 M(aP)=\prod_{\ell\mid aP}(1-\ell^{-1})
        \prod_{\ell\nmid aP}
             \left((1-\ell^{-1})\sum_{k\ge0}\frac{g(\ell^k)}{\ell^k}\right).
\]
In each unit class modulo $r$, its sum up to $D$ is
$DM(aP)/\varphi(r)+O(\tau(aP))$. For this estimate expand
$g=1*(g*\mu)$, then use inclusion--exclusion at the primes
dividing $aP$ that do not divide $r$. Absolute summability of
$g*\mu$ controls the sum of the errors.

Partial summation for $m\ge a/(xr)$ and averaging $Y_{a\bar m,r}$
over the unit classes gives the main term
$M(aP)w_A(r)/(a^2\varphi(r))$ in $\E_f Z_x$. For $r\le x^{-1/8}$
the sum of the errors is
\[
 \ll x\,\tau(P)\sum_{r\le x^{-1/8}} r\tau(r)^2
                     \sum_{a\ge1}\frac{\tau(a)}{a^3}.
\]
Here the coefficient bound for a unit numerator is
$Y_{a,r}\ll\tau(r)^2$. For larger $r$, both the sum and its main
term are bounded by a constant times
$\sum_{r>x^{-1/8},\,r\mid P^\infty}\tau(r)^2/r$.
By inserting $r^{1/2}$ the tail is at most
\[
 x^{1/16}\prod_{\ell\mid f}\sum_{j\ge0}(j+1)^2\ell^{-j/2}
 \ll_\varepsilon x^{1/16}f^\varepsilon .
\]
The product estimate follows by bounding each sufficiently large
prime factor by $\ell^\varepsilon$. The small-$r$ error is
$O_\varepsilon(f^\varepsilon x^{1/2})$ by the divisor bound.

The main terms over $a$ and $r$ form an Euler product. Whether
$\ell\mid f$ or $\ell\nmid f$, its factor is
\[
 (1-\ell^{-1})\left(1+\frac1{\ell^2-1}\right)
                 +\frac{\ell}{\ell^2-1}
       =(1-\ell^{-2})^{-1}.
\]
At a prime held fixed this uses \eqref{eq:local-short-mean}. At
the other primes one uses its expectation. Consequently
$\E_f Z_x=\zeta(2)+O_\varepsilon(f^\varepsilon x^{1/16})$ uniformly in the fixed coordinates.

The same error bound holds for $x>1/2$ by periodicity and
square summability.
By the definition of the sharp model,
\[
 F_x^\#=\int_0^1\frac{\sigma(t)}{b_1(t)}
                 Z_{x/\sqrt{b_1(t)}}\,dt .
\]
The error is integrable at both ends and the main term is
$\zeta(2)/(8\pi^2)=1/48$. We have therefore proved
$\E_f F_x^\#=1/48+O_\varepsilon(f^\varepsilon x^{1/16})$.

\subsection{From random residues to primes}
First keep $x\asymp X^{-b}$ fixed over the interval.
Truncate the denominators at $D_1=X^{(b+1/2)/2}$.
The uniform error is $O(X^\varepsilon/(xD_1))$ by the bound
$W_\#(v)\ll\min(1,v^{-3})$. Subtract $1/48$ and expand the
truncation in primitive Dirichlet characters. Denote by $B_f$
the Euclidean norm of the coefficients of exact conductor $f$,
including the centered constant at $f=1$. Orthogonal projection
onto the coordinates above and the claim give
\[
 B_f\ll_\varepsilon X^\varepsilon
       (x^{1/16}+1/(xD_1)).
\]
On the other hand a denominator $d$ contributes only to $f\mid d$,
and its uniform size is $O(\tau(d)^2/d)$ by the same kernel bound.
Hence $B_f\ll_\varepsilon X^\varepsilon/f$ for $f>1$.
Splitting at $X^\lambda$, with
$0<\lambda<\min(b/16,(1/2-b)/2)$, yields
$\sum_{f\le D_1}B_f^2
\ll_\varepsilon X^\varepsilon(X^\lambda(x^{1/8}+(xD_1)^{-2})+
X^{-\lambda})\ll X^{-\xi_3}$ for some $\xi_3>0$.
The dual multiplicative large sieve~\cite[\S7.5]{IK} over
$X<n\le2X$ costs $O(X+D_1^2)$. On primes $p>D_1$ the character
sum equals the centered truncation at $A_p$. Restoring the tail
gives a power saving in prime mean square, uniform in fixed
$x\asymp X^{-b}$.

Lastly bracket $p^{-b}$ by a geometric grid of ratio $1+X^{-\alpha}$
on $[(2X)^{-b},X^{-b}]$, including the endpoints. The function
$x^2 F_x^\#$ is nondecreasing. Thus the variable-scale squared
error is bounded by a constant times the sum of squared errors
on the grid plus $O(X^{-2\alpha})$. There are $O(X^\alpha)$
grid points. Taking $\alpha$ sufficiently small proves
\eqref{eq:power-primes}.

\section{Putting back the last weight}\label{sec:close}

Let $\nu_p$ put mass $|\tau_k(p)|^2/K^2$ at $(k-1)^2/K^2$
for each even $k\ge4$. Let $\mu_p$ be the positive measure
obtained from \eqref{eq:sharp-complex-heat} by putting each
mass at $b_1(y)\beta^2/c$ and integrating in $y$. Their Laplace
transforms are $M_p$ and $M_p^{\rm diag}$, and
$\mu_p([0,1])=F_x^\#(A_p)$. Let $0<\alpha<\min(a,r)$ and set
$\eta=X^{-\alpha}$. The threshold $(1-1/K)^2$ lies within
$\eta$ of one. For $0<\eta<1/4$, the boundary kernel is
$W_\#(v/\sqrt{1+\eta})-W_\#(v/\sqrt{1-\eta})$.
Solving the quadratic inequality in $y$ shows that the kernel
vanishes below $v_0\sqrt{1-\eta}$, where $v_0=1/(4\pi)$. It is
$O(\sqrt\eta)$ for $|v-v_0|\ll\eta$ and $O(\eta/\sqrt h)$
at bounded $v$ with $|v-v_0|\asymp h\gg\eta$. At large $v$,
the intervals have length $O(\eta/v^2)$ and density $O(1/v)$.

For fixed numerator $a$ and $x=p^{-b}$, a bounded band of width $h$ in
$v=a/(xd)$ contains $O((a/x)h+1)$ denominators $d\asymp a/x$.
The dyadic bands contribute $O(\eta a/x+\sqrt\eta)$. Weight by
$x^{-2}d^{-3+\varepsilon}$ and sum over $a$ to obtain
$O_\varepsilon(x^{-\varepsilon}(\eta+x\sqrt\eta))$. The large-$v$
sum with kernel $O(\eta(xd/a)^3)$ over $d\ll a/x$ and $a$ is
$O_\varepsilon(x^{-\varepsilon}\eta)$. Thus
$\mu_p([1-\eta,1+\eta])\ll_\varepsilon X^\varepsilon(\eta+x\sqrt\eta)$.

Bracket both cutoffs on $u\ge0$ by smooth functions $\varphi_\pm$
equal to one below $1-2\eta$ and zero above $1+2\eta$.
Take smooth transitions of width $\eta$ on the left and right
of $[1-\eta,1+\eta]$ respectively. Extend smoothly to a fixed
compact interval to the left of zero. Their first derivatives
have bounded $L^1$ norm, and the $j$th have norm $O_j(\eta^{1-j})$.
By integration by parts, the Fourier transforms of $e^u\varphi_\pm(u)$
have $L^1$ norm $O(\log X)$ and tail
$O_j((\eta X^r)^{1-j})$ beyond angular frequency $X^r/2$.
The tilted masses have prime mean $O(\log^3 X)$ by
\eqref{eq:complex-first} at $1$ and the model bound
$M_p^{\rm diag}(1)\ll\log^3 X$.
Fourier inversion, using the triangle inequality under the
prime average, therefore gives
\[
 \E_X\left|\int\varphi_\pm\,d(\nu_p-\mu_p)\right|
 \ll X^{-\xi}\log X+O_j((\eta X^r)^{1-j}\log^3 X).
\]
Take $j$ large. The brackets, the boundary estimate and
\eqref{eq:power-primes} give the first assertion of
Theorem~\ref{thm:power} in the longer range. Markov's inequality
with half the saving gives its exceptional set assertion.

\section{Short sums by tensor products}\label{sec:short}

We prove the assertion for $0<a<3/20$ independently of Sections~2--6.
Write $H=X^a$ and let $\E_X$ average over $X<p\le2X$. We will show
that for each integer $1\le R<X/2$,
\begin{equation}\label{eq:shortbound}
 \E_X|S_p-1/48|^2\ll_{a,\varepsilon} X^\varepsilon
 \left(\frac{R^3}{H}+\frac{H^7}{XR}+\frac{H^3R}{\sqrt X}+H^{-2}+\frac{H^4}X\right).
\end{equation}
A square at $p$ occurs in a positive sum at each integer $pr^4$
with $R\le r<2R$. This gives the factor $1/R$ in the second term.
The third term accounts for repeated prime factors on the reflected
side. We first prove the estimate for a block and then control
all disjoint intervals at once.

\subsection{Removing the dimension}

Let $\mathcal B_k$ consist of the normalized Hecke eigenforms of
weight $k$ and level one. Write $\lambda_f(p)$ for the unitary
eigenvalue, $d_k=|\mathcal B_k|$, and $\pi_f$ for the corresponding
unitary representation. At every prime the two parameters of $f$ have
product one and absolute value one by Deligne~\cite{Deligne}.
The identity $\lambda_f(p)^2-1=\lambda_{\operatorname{Sym}^2\pi_f}(p)$
gives
\[
 \tau_k(p)^2-d_k=
 2\sum_{\{f,g\}\subset\mathcal B_k,\ f\ne g}
       \lambda_{\pi_f\boxtimes\pi_g}(p)
 +\sum_{f\in\mathcal B_k}\lambda_{\operatorname{Sym}^2\pi_f}(p).
\]
The first sum uses unordered pairs. We call the representations in
these two sums the families of rank four and rank three, respectively.

In each family the representations are cuspidal, unramified at all
finite primes, with trivial central character, and occur only once
as $k$ varies. Here are the details. A twist relating two forms would
be quadratic by their central characters and unramified at every finite
prime by their level, hence trivial over $\mathbf Q$. This also excludes
a dihedral self-twist. Cuspidality follows from Ramakrishnan's
Theorem~M and the Gelbart--Jacquet adjoint lift
\cite[Sections~3 and 4.1]{Rama}. The adjoint lifts distinguish the
forms by \cite[Theorem~4.1.2]{Rama}. For the rank-four family, take
the exterior square of the unramified parameters. Since the two
determinants are one, it is the direct sum of the two adjoint
parameters. Strong multiplicity one for isobaric sums then recovers
the unordered pair. This argument only uses the exterior square at
the level of matrices.

\subsection{Repeating a square at different integers}

Choose a block of weights up to $(2X)^a$ and fix one of the two ranks
$m$. Denote the resulting family by $\mathcal P$ and its size by $M$.
For $|c_\Pi|\le2$ put
\[
 A(p)=\sum_{\Pi\in\mathcal P} c_\Pi\lambda_\Pi(p),\qquad
 B(n)=\sum_{\Pi,\Pi'\in\mathcal P} c_\Pi\overline{c_{\Pi'}}
                  \lambda_{\Pi\times\widetilde{\Pi'}}(n).
\]
The last coefficient belongs to the full finite Rankin--Selberg
$L$-function. Its positivity after summation over the family is a
special case of~\cite[Proposition~4.7]{PT}. We need a particular
summand. For the parameter list $\alpha_\Pi(q)$ at $q$, the Cauchy
identity for Schur polynomials gives
\[
 B(n)=\sum_{(\nu_q)}
 \left|\sum_{\Pi\in\mathcal P}c_\Pi
      \prod_{q^j\parallel n}s_{\nu_q}(\alpha_\Pi(q))\right|^2 ,
\]
where at each prime the partition $\nu_q$ has size $j$ and at most
$m$ parts. Indeed this follows by expanding the product of the
$m^2$ local geometric series and using multiplicativity before the
family sum. For $p\nmid r$, take the partition $(1)$ at $p$ and
$(e,\ldots,e)$ with $m$ entries at every $q^e\parallel r$.
The latter Schur polynomial is the $e$th power of the determinant,
hence equals one throughout the family. We have proved
\[
                         B(pr^m)\ge |A(p)|^2.
\]
All these integers for $X<p\le2X$ and $R\le r<2R$ are distinct,
since $r<X$. Fix a nonnegative smooth function $W$ supported in
$(1/2,64)$ and at least one on $[1,32]$. Thus with $Y=XR^m$,
\[
 R\sum_{X<p\le2X}|A(p)|^2\le\sum_n W(n/Y)B(n).
\]

\subsection{The cost of the other coefficients}

The $M$ equal pairs cost $O_\varepsilon(MY^{1+\varepsilon})$ by
the divisor bound, since every finite parameter has absolute value
one. For distinct $\Pi,\Pi'$ we claim
\[
 \sum_n W(n/Y)\lambda_{\Pi\times\widetilde{\Pi'}}(n)
 \ll_\varepsilon X^\varepsilon H^{u_m},\qquad u_4=6,\quad u_3=4.
\]
The finite conductor is one. The Rankin--Selberg completion is entire
of order one and has its standard functional equation
\cite[Section~3.2]{PT}. A nontrivial imaginary norm twist is excluded
by the central characters.

To count the factors at infinity, write $I_j$ for the real Weil
representation induced from $(z/|z|)^j$ on $\mathbf C^\times$,
so $I_0=1\oplus\operatorname{sgn}$. A form of weight $k$ has parameter
$I_{k-1}$. Thus the rank-four parameter is
$I_{2k-2}\oplus I_0$ and the rank-three parameter is
$I_{2k-2}\oplus\operatorname{sgn}$. These follow by the tensor
product rule $I_i\otimes I_j=I_{i+j}\oplus I_{|i-j|}$ for positive
$i,j$ and the local factors of the lifts~\cite[Sections~3 and 4]{Rama}.
For weights $k,l$ put $v=k-1$, $w=l-1$. In rank four the factors
$\Gamma_{\mathbf C}(s+\mu)$ have shifts
\[
                  v+w,\quad |v-w|,\quad v,v,\quad w,w,\quad 0,0.
\]
In rank three the shifts are $v+w,|v-w|,v,w$ with an additional
$\Gamma_{\mathbf R}(s)$. In particular no more than $u_m$ complex
factors have shifts growing with $H$, even for equal weights.

Move the Mellin integral to $\Re s=-\rho$ with $0<\rho<1/4$.
On the reflected line absolute convergence bounds the finite part
by $\zeta(1+\rho)^{m^2}$. Stirling's formula bounds the ratio for
each complex factor by $O_\rho((1+\mu+|\Im s|)^{1+2\rho})$.
The remaining fixed factors cost only a polynomial in $1+|\Im s|$.
The Mellin transform of $W$ decays faster than any such polynomial.
Finite order and the two boundary bounds give polynomial growth in
the intervening strip by Phragm\'en--Lindel\"of. The integral is
therefore $O_\rho(Y^{-\rho}H^{u_m(1+2\rho)})$, proving the claim
on taking $\rho$ small. Consequently
\begin{equation}\label{eq:block}
 \sum_{X<p\le2X}|A(p)|^2
 \ll_\varepsilon X^\varepsilon
 \left(MXR^{m-1}+M^2H^{u_m}/R\right).
\end{equation}

\subsection{A second average after the functional equation}

Bound~\eqref{eq:block} treats each unequal pair separately. Its
rank-four term would cost $H^8/(XR)$ in the normalized mean
square. To improve it, keep the sum over forms on the reflected
side of the functional equation. In this step $c_\Pi=2$ for every
unordered pair of distinct forms. All the pairs in a weight are
included. Put $Y=XR^4$.

\paragraph{A fixed-weight estimate.}
For $k\le(2X)^a$, $V\ge1$, and $|u_f|\le1$,
\begin{equation}\label{eq:fixeddual}
 \sum_{m\le V}\left|\sum_{f\in\mathcal B_k}u_f\lambda_f(m)\right|^2
 \ll_\varepsilon (VH)^\varepsilon(HV+H^3).
\end{equation}
Here $\lambda_f(m)$ is the normalized Hecke eigenvalue at any
positive integer. To see this, apply the Schur identity above at
rank two and take the one-row partition at each prime dividing
$m$. Its Schur polynomial is the complete symmetric function,
precisely the local Hecke coefficient. The positive sum with
a smooth majorant on a dyadic interval of length comparable to
$V'$ costs $O_\varepsilon((V'H)^\varepsilon(HV'+H^3))$:
the diagonal costs $O_\varepsilon(H(V')^{1+\varepsilon})$,
and at most $O(H^2)$ unequal pairs cost $O_\varepsilon(H^{1+\varepsilon})$
each by the same contour shift with shifts $k-1,0$. Summing dyadic
intervals proves~\eqref{eq:fixeddual}.

\paragraph{Factoring the coefficients at repeated primes.}
Fix $k,l$ in the block. For ordered pairs $f\ne g$ of weight $k$
and $h\ne i$ of weight $l$, omit equal unordered pairs and let
$C_{kl}(n)$ be the sum of the dual Rankin--Selberg coefficients
at $n$ for these choices. The ordered convention includes the two
multiplicity factors. We claim
\begin{equation}\label{eq:dualcoeff}
 \sum_{L\le n<2L}|C_{kl}(n)|
 \ll_\varepsilon (HL)^\varepsilon
       \left(H^3L+H^5\sqrt L\right),\qquad L\ge1.
\end{equation}
Write $n=dm$ with $d$ squarefull, $m$ squarefree and $(d,m)=1$,
putting each full prime power of exponent at least two into $d$.
At $m$ the coefficient is exactly
$\lambda_f(m)\lambda_g(m)\lambda_h(m)\lambda_i(m)$.
At $d$ expand the sixteen geometric series at each prime.
There are at most $\tau_{16}(d)$ terms, the order-sixteen divisor
function. Each is of the form $u_f v_g w_h z_i$, with factors
of modulus one depending on $d$ and on the chosen term, independently
of $m$. Indeed we can order the two parameters of every form at
each prime in advance. This uses only unramified tempered parameters.

For each such term first allow all choices of the four forms
independently. The sum over $h,i$ is bounded by $O(H^2\tau(m)^2)$
by Deligne.
Removing $f=g$ or $h=i$ costs at most
$O(H^3\tau(m)^4)$ per $m$, and equal unordered pairs cost at most
$O(H^2\tau(m)^4)$. For the unrestricted sum apply Cauchy--Schwarz
in $m$ to the two sums over $f$ and $g$, using~\eqref{eq:fixeddual}
with $V=2L/d$. Indeed the part depending on these two forms costs
\[
 \sum_{m\le V}
 \left|\sum_f u_f\lambda_f(m)\right|
 \left|\sum_g v_g\lambda_g(m)\right|
 \ll_\varepsilon (VH)^\varepsilon(HV+H^3).
\]
Here we enlarged the range after taking absolute values. The cost for this $d$, including the omitted equalities
and the divisor factors, is
\[
 \ll_\varepsilon (HL)^\varepsilon
                 \left(H^3L/d+H^5\right).
\]
There are $O(\sqrt L)$ squarefull $d\le2L$ and their reciprocals
have bounded sum. This proves~\eqref{eq:dualcoeff}.

\paragraph{The length on the reflected side.}
Use the eight complex shifts $\mu$ listed above with multiplicity.
Put $Q=\prod_\mu(1+\mu)^2\ll H^{12}$ and $N=Q/Y$. The gamma
factors and root number are common to each fixed $k,l$: the
finite places are unramified and the parameters at infinity
depend only on the weights. Move first to $\Re s=-1$ as above
for each unequal pair and expand the reflected absolutely
convergent series. Up to a common factor of modulus one, the
total for these weights is
\[
 \sum_{n\ge1}\frac{C_{kl}(n)}n\,V_{kl}(nY),\qquad
 V_{kl}(u)=\frac1{2\pi i}\int_{(-1)}
 \widehat W(s)u^s
 \prod_\mu\frac{\Gamma_{\mathbf C}(1-s+\mu)}
                 {\Gamma_{\mathbf C}(s+\mu)}\,ds ,
\]
where $\widehat W$ denotes the Mellin transform. For each kernel
separately we may move to $3/4$, since the first possible pole
is at $1$. The two lines and uniform Stirling bounds give
\[
 |V_{kl}(nY)|\ll\sqrt Q\min\{(n/N)^{3/4},(n/N)^{-1}\}.
\]
In particular~\eqref{eq:dualcoeff}, summed over dyadic $L$, costs
\[
 \ll_\varepsilon X^\varepsilon\sqrt Q
       (H^3+H^5/\sqrt N)
 \ll_\varepsilon X^\varepsilon (H^9+H^5\sqrt Y)
\]
for this $k,l$. For $L<N$ the two sums decay with powers $3/4$
and $1/4$ of $L/N$. For $L\ge N$ use $N/L$, also when $N<1$.
Keeping $Q$ until after summation handles nearly equal weights.

\subsection{The varying last weight}

Pad the ordered even weights with empty entries to a power of two.
Each interval is a union of maximal dyadic blocks contained in it.
At most two occur at each scale, since each parent of a maximal
block must cross an endpoint. Cauchy--Schwarz costs $O(\log X)$
per squared interval sum. In a disjoint collection no block is used
twice. The sum of squared errors is therefore bounded by $O(\log X)$
times the sum of squared block errors over the whole tree.
This last bound is independent of the collection, so we may maximize
before averaging over primes.

At each scale, every $k,l$ belongs to at most one common block.
There are $O(H^2)$ such choices. Since $d_k=k/12+O(1)$, there
are $O(H^3)$ rank-four representations in total. Including the
diagonal, the sum of the rank-four bounds at this scale is thus
\[
 \ll_\varepsilon X^\varepsilon R^{-1}
       (H^3Y+H^{11}+H^7\sqrt Y).
\]
In rank three take $R=1$ in~\eqref{eq:block}. The family sizes sum
to $O(H^2)$ and their squares sum to $O(H^4)$, so the cost is
$O_\varepsilon(X^\varepsilon(H^2X+H^8))$. Combine the two ranks
by the triangle inequality in mean square. Divide by
$H^4(\pi(2X)-\pi(X))$ and absorb logarithms into $X^\varepsilon$.
This gives the right side of~\eqref{eq:shortbound} for the
normalized maximum in the introduction. For a single prefix,
we have $p^a\asymp H$ and
$\sum_{4\le k\le p^a,\ 2\mid k}d_k=p^{2a}/48+O(H)$. Thus the squared
dimension error is $O(H^{-2})$. This proves~\eqref{eq:shortbound}.

At $R_0=H^2X^{-1/4}$ the first three terms of
\eqref{eq:shortbound} are all $H^5X^{-3/4}$. Decreasing $R$
increases the second term, and increasing it increases the first.
The restriction $R\ge1$ becomes active at $a=1/8$.
Take $R=\lceil\max(1,R_0)\rceil$. Up to $X^\varepsilon$
the right side of~\eqref{eq:shortbound} is
\[
 \ll \begin{cases}
 X^{-a},&0<a\le1/8,\\
 X^{5a-3/4},&1/8<a<3/20 .
 \end{cases}
\]
This establishes the claimed mean square. Cauchy--Schwarz and
Markov's inequality give the other conclusions of
Theorem~\ref{thm:power}. Since $149/1000<3/20$, the two proofs
cover the full interval.

\section{The leading mean square with a Galois input}\label{sec:new}

We prove Theorem~\ref{thm:four}. Keep both families from
Section~\ref{sec:short}. Each member $\Pi$ has a unique
weight $k(\Pi)$ and coefficient $c_\Pi=2$ in rank four,
$c_\Pi=1$ in rank three. The extra input is qualitative. We derive
uniform estimates from the automorphic functional equations.

\subsection{Why the same weight is allowed}

For any two members, of equal or different ranks, put
$L(s)=L(s,\Pi\times\widetilde{\Pi'})$ in unitary normalization.
We need that $L$ has no zeros for $\Re s>1/2$.
The regular algebraic statement of \cite[Theorem~9.17]{BSD}
does not apply directly to every $\Pi$. The tensor of two
weight-$k$ forms has the middle Hodge weight $k-1$ twice.
We use the earlier theorem \emph{Pole and Tate multiplicity}
in Section~9 of \cite{BSD}.

Fix the forms and an auxiliary prime $\ell$. Use the two-dimensional
Galois representations of Deligne \cite{Galois,Deligne}, in the convention
with arithmetic Frobenius roots of absolute value $p^{(k-1)/2}$.
Take their tensor product for a distinct pair and the symmetric square
for a repeated form. Call the result $V_\Pi$. It has weight
$2(k-1)$. In both ranks the normalized local parameters are
self-dual, so we use $V_\Pi\otimes V_{\Pi'}$ without a dual.
This representation is continuous and unramified away from $\ell$.
The characteristic polynomials of Frobenius away from $\ell$
have coefficients in the integers of the compositum of the coefficient
fields. Indeed these coefficients are separately symmetric integral
polynomials in each pair of roots. In every complex embedding the
roots have modulus $p^{k(\Pi)+k(\Pi')-2}$. These are the
integrality and size conditions in \cite[Section~9]{BSD}, with
trivial Artin twist. Shifting by $k(\Pi)+k(\Pi')-2$ gives our local
factors, so the cited result gives nonvanishing. The restored
factor at $\ell$ is finite and nonzero in this half-plane.
No constant depending on the coefficient fields is used below.

\subsection{A uniform prime estimate}

Write $\delta=\mathbf 1_{\Pi=\Pi'}$. The finite conductor is one.
By Rankin--Selberg theory \cite[Section~3.2]{PT}, the only possible
pole of the finite function in $\Re s>0$ is a simple pole at $1$
when $\delta=1$. The central characters rule out nonzero imaginary
twists. The completion has order one after removal of its poles.
Its degree is at most 16 and its real gamma shifts
are nonnegative and $O(1+H)$ by the parameter lists of
Section~\ref{sec:short}, also when multiplying the two different
lists. Here $k(\Pi),k(\Pi')\le(2X)^a$ and $H=X^a$.

For $X\le y\le2X$ we claim uniformly that
\begin{equation}\label{eq:orth}
 \sum_{X<p\le y}\left(\lambda_\Pi(p)
       \overline{\lambda_{\Pi'}(p)}-\delta\right)
       \ll_\varepsilon X^{1/2+\varepsilon}.
\end{equation}
For this centering use the same input for $\zeta$, obtained by
taking the trivial representation. For either finite function
$L$ set $G(s)=((s-1)/(s+1))^\delta L(s)$, with $\delta=1$
for $\zeta$. For $0<\eta<1/4$ we have
\[
 |G'(s)/G(s)|\ll_\eta\log(3+H+|\Im s|),
 \qquad 1/2+\eta\le\Re s\le2.
\]
Indeed on $\Re s=4$ the Euler product is absolutely bounded.
On $\Re s=-1/4$ the functional equation, Stirling's formula and
absolute convergence at $5/4$ give a fixed power of $3+H+|\Im s|$.
On compact ranges the gamma quotients are bounded since the
numerator arguments stay in the right half-plane and the reciprocal
gamma function is entire. Divide by a sufficiently large fixed power
of $3+H+s$ and apply Phragm\'en--Lindel\"of in this strip.
Thus $\log|G|$ has a logarithmic upper bound.
On the disk about $2+it$ of radius $3/2-\eta/2$ take the analytic
logarithm given at the center by the Euler product and the rational
factor. Its central value is bounded. Borel--Carath\'eodory on
radius $3/2-3\eta/4$ and Cauchy's estimate give the claim.

Apply truncated Perron inversion to $-L'/L$ at the half-integer
$\lfloor y\rfloor+1/2$, with height $X^2$ and initial real part
$1+1/\log X$. The coefficients are bounded by $16\Lambda(n)$,
where $\Lambda$ denotes the von Mangoldt function. For $n$ within
a factor two of the endpoint the truncation error is
$O(X^{-1}\log^2 X)$ by summing inverse distances to the
half-integer. Farther away the same bound follows by absolute
summation. On moving to $1/2+\eta$ the residue contributes
$\delta y+O(1)$. The horizontal integrals are
$O(X^{-1}\log X)$ and the new line costs
$O_\eta(X^{1/2+\eta}\log^2 X)$ by the preceding bound.
Subtract $\delta$ times the corresponding zeta sum, remove higher
powers at cost $O(\sqrt X\log X)$ and use partial summation.
Taking $\eta<\varepsilon$ proves \eqref{eq:orth}.

\subsection{Counting the diagonal}

For one weight block containing $M$ representations, expansion and
\eqref{eq:orth} bound its mean square by
$O_\varepsilon(M+M^2 X^{-1/2+\varepsilon})$.
At every dyadic scale $\sum M\ll H^3$ and $\sum M^2\ll H^6$.
The argument for disjoint intervals at the end of
Section~\ref{sec:short} therefore gives the asserted maximal estimate,
including the two logarithms from the tree. Taking the prefix gives
the first conclusion for $S_p$.

For the limit put $K=p^a$ and
$B_p=K^{-2}\sum_{4\le k\le K,\ 2\mid k}(\tau_k(p)^2-d_k)$.
For each ordered pair of representations the cutoff keeps exactly
the primes with $p^a\ge\max(k(\Pi),k(\Pi'))$. Partial summation
of \eqref{eq:orth} on this final interval costs $O(H^{-4})$
for the factor $p^{-4a}$. Thus the total error from the
$O(H^6)$ pairs after prime averaging is
$O_\varepsilon(H^2X^{-1/2+\varepsilon})$. The diagonal at $p$ is
\[
 K^{-4}\sum_{\substack{4\le k\le K\\2\mid k}}
       \left(4\binom{d_k}{2}+d_k\right)
 =\frac{1}{432K}+O(K^{-2}),
\]
since the even squares sum to $K^3/6+O(K^2)$.
For fixed $0<a<1/6$ the total error is $o(H^{-1})$.
Replacing $B_p$ by $S_p-1/48$ adds $O(H^{-1})$ pointwise,
so Cauchy--Schwarz changes its second moment by $O(H^{-3/2})$.
Finally the prime number theorem gives
$X^a\E_X p^{-a}\to\int_1^2 u^{-a}\,du$, as required.

\paragraph{Acknowledgment of AI assistance.}
OpenAI Codex drafted the quantitative argument and helped with
literature searches, arithmetic checks and exposition. Anthropic Claude helped review the earlier short-sum argument. Codex developed the separate deduction in Section~\ref{sec:new}. The author is responsible for the
mathematics. The finite checks in the source archive play no role in the proof.

\begingroup
\small\raggedright

\endgroup
\end{document}